\documentclass[11pt,letterpaper]{article}
\usepackage[T1]{fontenc}
\usepackage{upquote,lmodern,amsmath,amssymb,amsthm,booktabs,microtype}
\usepackage[margin=1in]{geometry}
\usepackage{xcolor}
\usepackage[colorlinks=true,allcolors=blue!50!black]{hyperref}
\newtheorem{theorem}{Theorem}
\newtheorem{lemma}[theorem]{Lemma}
\newtheorem{proposition}[theorem]{Proposition}
\newtheorem{corollary}[theorem]{Corollary}

\newcommand{\Q}{\mathbb Q}
\newcommand{\Z}{\mathbb Z}
\newcommand{\C}{\mathbb C}
\newcommand{\E}{\mathbb E}

\newcommand{\D}{\mathbb D}
\newcommand{\bz}{\bar z}
\hypersetup{pdftitle={The Mathieu property for intervals, disks and rotation-invariant measures},pdfauthor={Christopher D. Long}}
\title{The Mathieu property for intervals, disks\\and rotation-invariant measures}
\author{Christopher D. Long}
\date{3 January 2027}
\begin{document}
\maketitle
\begin{abstract}
We give cubic counterexamples to the Mathieu property for a positive analytic density on an open interval and for area on the whole disk. Degree three is minimal for both disk area and the class of compactly supported positive measures on the real line. For the disk weight $(1-|z|^2)^{b-1}$ with $b>0$, the integration kernel is Mathieu exactly when $b$ is irrational. For first-order Rodrigues operators with constant leading coefficients the generalized Image Conjecture holds in one variable and fails in every higher dimension. In dimensions at least three a single quartic works for every rotation-invariant probability measure with finite moments except the point mass at zero. Its homogenization gives a four-variable counterexample to the Generalized Vanishing Conjecture for the square of a Laplacian.
\end{abstract}

\section{A cubic on the whole disk}
For a linear functional $L$ on complex polynomials, call its kernel a \emph{Mathieu subspace} if $L(f^m)=0$ for every $m\ge1$ implies $L(qf^m)=0$ for every fixed polynomial $q$ and all sufficiently large $m$. In the integration problem of Zhao \cite[Conjecture 3.2]{zhao}, Derksen, van den Essen and Zhao \cite[Proposition 1.2 and Remark 1.3]{devz} gave a counterexample on a half-disk and singled out univariate polynomials, whole disks and squares. They proved the disk assertion for homogeneous $f$ \cite[Corollary 4.5]{devz}. Rudge \cite[Corollary 1.14]{rudge} gives a positive result for the square. We treat the disk first, then use the mean-value property on the disk to construct interval measures. The univariate integral and image questions have different answers.

Write $z=x+iy$, $\bz=x-iy$, $u=z\bz$ and let $L$ be normalized area on $\D=\{|z|<1\}$.
\begin{theorem}\label{cubic}
For $P=(1+z)((1+z)\bz-1)$ and every $m\ge1$,
\[
 L(P^m)=0,\qquad L(zP^m)=\frac{1}{m+1}.
\]
No polynomial of degree at most two violates the Mathieu implication.
\end{theorem}
\begin{proof}
Write $\partial_{\bz}=(\partial_x+i\partial_y)/2$. Since $m+1\ge2$, the polynomial $H=P^{m+1}/((m+1)(1+z)^2)$ satisfies $\partial_{\bz}H=P^m$ because $\partial_{\bz}P=(1+z)^2$. On the circle $H=(1+z)^{m-1}z^{-m-1}/(m+1)$. Green's formula gives, for $k=0,1$,
\[
 L(z^k P^m)=\frac{1}{2\pi i}\oint_{|z|=1}z^k H\,dz
 =\frac{[z^{m-k}](1+z)^{m-1}}{m+1}.
\]

For minimality let $L(f^j)=0$ for $1\le j\le5$ and $\deg f\le2$. The first equation gives
\[
 f=Az^2+B(u-1/2)+C\bz^2+Dz+E\bz.
\]
Put $X=AC$, $Y=DE$, $T=AE^2+CD^2$. Using $L(z^i\bz^j)=\mathbf1_{i=j}/(i+1)$, the next two equations give $12Y=-B^2-8X$ and $2T=-B(X+Y)$. Substitution into the fourth and fifth moments gives
\begin{align*}
 0=720 L(f^4)&=19B^4-272B^2X-1376X^2,\\
 0=48 L(f^5)&=B(B^4-18B^2X-160X^2).
\end{align*}
If $B\ne0$, put $t=X/B^2$. Subtracting 19 times the second normalized equation from the first gives $t(70+1664t)=0$. Neither root solves $1-18t-160t^2=0$. Thus $B=X=Y=T=0$. Since $(AE^2)(CD^2)=XY^2=0$, both summands of $T$ vanish. Hence $f$ uses only positive powers of $z$ or only positive powers of $\bz$, or is zero. A fixed multiplier cannot balance the angular exponents for large $m$.
\end{proof}

\section{A positive density on an interval}
Van den Essen and Zhao \cite[Conjectures 5.1 and 5.4]{ez} ask whether the integration kernel is always Mathieu in one variable and, in the case of infinite support, whether only zero can have all sufficiently high moments zero. Here the freedom to choose the positive measure is essential.

\begin{lemma}\label{arc}
Let $K\subset\C$ be compact, of area zero and with connected complement. A finite complex measure supported on $K$ with all nonnegative integer moments zero vanishes.
\end{lemma}
\begin{proof}
The Cauchy transform $C(z)=\int(z-w)^{-1}\,d\mu(w)$ is zero near infinity by geometric expansion, hence off $K$ by analytic continuation. It is locally integrable by Fubini, since $1/|z|$ is locally integrable in the plane. Thus $C=0$ almost everywhere. For any compactly supported smooth test function $\varphi$, Green's formula outside a shrinking circle about $w$ gives
\[
 \int_{\C}\frac{\partial_{\bz}\varphi(z)}{z-w}\,dx\,dy=-\pi\varphi(w).
\]
Integrate in $w$ and apply Fubini to conclude $\int\varphi\,d\mu=0$.
\end{proof}

\begin{theorem}\label{interval}
For each integer $d\ge3$ set $\omega=\exp(2\pi i/d)$, $w(t)=1+(\omega-1)t$ and $f(t)=w(t)^d$. There is a probability measure $\mu$ with a strictly positive real analytic density on $(0,1)$ such that
\[
 \int f^m\,d\mu=0\quad(m\ge1),\qquad
 \int w^j f^m\,d\mu\ne0\quad\text{for infinitely many }m
\]
for each $1\le j<d$. In particular the linear multiplier $t$ suffices. For a compactly supported finite positive measure on the real line, a polynomial of degree at most two cannot violate the Mathieu implication.
\end{theorem}
\begin{proof}
Use the regular polygon Schwarz--Christoffel integral, as in \cite[p.~26]{polygon}, normalized by
\[
 \Phi(\zeta)=c\int_0^\zeta (1-v^d)^{-2/d}\,dv,\qquad
 c^{-1}=\int_0^1(1-v^d)^{-2/d}\,dv.
\]
Choose the branch equal to one at zero. The primitive extends continuously to the closed disk, since the singularities have exponent $-2/d>-1$. We have $\Phi(\omega\zeta)=\omega\Phi(\zeta)$ and $\Phi(1)=1$. For $0<\theta<2\pi/d$,
\[
 \frac{d}{d\theta}\Phi(e^{i\theta})=
 c\,e^{i(\pi/2+\pi/d)}\bigl(2\sin(d\theta/2)\bigr)^{-2/d}.
\]
Thus $\Phi(e^{i\theta})=w(t(\theta))$ with $t$ increasing analytically from zero to one and having positive derivative in the open arc. Take $\mu$ to be the law of $t(\theta)$ for $\theta$ uniform on this arc. The inverse derivative gives the asserted density. Rotational symmetry and the mean-value formula now give
\[
 \int f^m\,d\mu=\frac1{2\pi}\int_0^{2\pi}\Phi(e^{i\theta})^{dm}\,d\theta=0.
\]

Let $\nu_k$ be the law of $\omega^k w(t)$ for $t$ of law $\mu$. If the assertion for $j$ failed, then the complex measure
\[
 \eta=\sum_{k=0}^{d-1}(1-\omega^{-jk})\nu_k
\]
would have all sufficiently high moments zero. Indeed its moment of order $n$ is
$d(\mathbf1_{n\equiv0}-\mathbf1_{n\equiv j})\int w^n\,d\mu$, with congruences modulo $d$. The coefficient of $\nu_0$ is zero, so $\eta$ is supported on the polygonal arc consisting of the other $d-1$ closed sides. The complement is connected and the arc avoids zero. Lemma~\ref{arc} applied to $z^M\,d\eta(z)$ for large $M$ implies $\eta=0$, impossible on the interior of the side from $\omega$ to $\omega^2$, where only $\nu_1$ contributes and $1-\omega^{-j}\ne0$. The case $j=1$ gives the claim for $t$ by subtracting the pure moment.

Finally let $p$ have degree at most two and suppose its positive moments vanish. The image of a closed bounded interval containing the support lies in a line or is a simple parabolic arc. In the noncollinear case a real projection annihilating the quadratic coefficient is injective on the parametrization. The image together with zero has area zero and connected complement. Subtract from the pushforward its total mass times $\delta_0$ and apply Lemma~\ref{arc}. Thus $p=0$ almost everywhere.
\end{proof}
For $d=3$ this gives a cubic on a single interval. This disproves both interval assertions and hence \cite[Conjecture 3.2]{zhao} already in one variable. Taking products with independent probability measures having all moments finite preserves the counterexample.

\section{The arithmetic of disk weights}
For $b>0$ define the probability average
\[
 L_b(f)=\frac b\pi\int_{\D}f(1-u)^{b-1}\,dx\,dy,\qquad u=z\bz.
\]
The variable $u$ has the beta law with shapes $(1,b)$. Under rotation a monomial $z^r\bz^s$ has angular weight $r-s$. The embedding $z\mapsto t$, $\bz\mapsto u/t$ takes $\C[x,y]$ into $\C[u,t^{\pm1}]$ and preserves these weights as exponents of $t$. In polar coordinates, angular integration selects the constant term. Hence on the larger algebra we can use the extension
\[
 L_b(u^jt^\ell)=\mathbf1_{\ell=0}M_j,\qquad M_j=\frac{j!}{(1+b)_j},
 \qquad (a)_j=\prod_{i=0}^{j-1}(a+i).
\]
The rational beta theorem \cite[Theorem 1]{beta} gives failure on the larger algebra for rational $b$. For the disk, both the witness and the multiplier have to belong to the smaller algebra. In particular $t^{-1}$ is unavailable.

\begin{theorem}\label{weights}
The kernel of $L_b$ on $\C[x,y]$ is Mathieu if and only if $b$ is irrational. For irrational $b$ and nonzero $f$, eventual vanishing of $L_b(f^m)$ is equivalent to all angular weights of $f$ having the same strict sign.
\end{theorem}
\begin{proof}
\emph{Rational parameters.} Write $b=h/d$ with $h,d$ positive integers. Reflect the radial variable as in the integral-shape construction of \cite[Section 2]{beta} and set
\[
 P_d=\frac{1+z}{z}\bigl(1-(1-u)(1+z)^d\bigr).
\]
The bracket is divisible by $z$ in $\C[z,\bz]$, and $P_1=P$. In fact $P_d=(1+z)^{d+1}\bz-(1+z)\sum_{i=0}^{d-1}(1+z)^i$. For $n\ge h$ and $k=0,h$, first average at fixed radius $0<|z|<1$. Only the constant angular term survives. Then integrate $(1-u)^j$ to get
\[
 L_b(z^k P_d^n)=
 \sum_{j=0}^n(-1)^j\binom nj\binom{n+dj}{n-k}\frac{b}{b+j}.
\]
As a polynomial in $j$, the second binomial takes values $0$ and $1$ at $-b$ for $k=0$ and $h$, respectively. Subtract this value and divide by $b+j$. The quotient has degree less than $n$, so its alternating binomial sum is zero by the $n$th finite difference. The remainder gives
\[
 L_b(P_d^n)=0,\qquad L_b(z^hP_d^n)=b\int_0^1 s^{b-1}(1-s)^n\,ds>0.
\]
Take $f=P_d^h$, $q=z^h$ and $n=hm$.

\emph{Irrational parameters.} Strict sign forces zero angular average of every positive power and of $qf^m$ for $m>\deg q$ when $q\ne0$. For transcendental $b$ the converse follows from \cite[Corollary 7]{radial} with numerator parameter 1 and free denominator parameter $1+b$. For algebraic irrational $b$ we use primes where the denominator parameter reduces outside the prime field.

Suppose the convex hull of the angular weights of $f$ contains zero. As in \cite[Section 2]{radial}, take the lowest point $(a,0)$ above weight zero in the convex hull of the pairs $(j,\ell)$. Choose $\lambda$ with $j+\lambda\ell\ge a$ on the support, by a supporting line (at an endpoint take a sufficiently steep slope). The equality terms have distinct weights whose hull contains zero. Set $u=1$ in these terms. By the Laurent polynomial theorem \cite[p.~222]{dvdk}, some power $k\ge1$ of the resulting Laurent polynomial has nonzero constant term. Thus $R=f^k$ has
\[
 D=ka\in\Z_{\ge0},\qquad C=[u^Dt^0]R\ne0,\qquad j+\lambda\ell\ge D
 \quad ((j,\ell)\in\operatorname{supp}R).
\]
Only equality terms can contribute at $(D,0)$.

Assuming eventual vanishing, specialize the coefficients to algebraic numbers keeping $C\ne0$. Indeed take a closed point of the finitely generated $\overline{\Q}$-algebra generated by the coefficients and $C^{-1}$. Every zero identity persists since $b$ is fixed and algebraic. The support can only shrink and the supporting inequality persists. In a finite Galois extension of $\Q$ containing these data, choose an automorphism moving $b$. Chebotarev \cite[Theorem 25.9]{cheb} gives infinitely many unramified primes $p$ with a place having this Frobenius, since we may choose the place within its conjugacy class. Omit finitely many primes so all data are integral there, $C$ is a unit, and the chosen conjugate of $b$ differs from $b$ modulo the place. Thus $b$ reduces outside $\mathbb F_p$ and every $b+i$ for $i\in\Z$ is a unit.

Divide $L_b(R^p)$ by $M_{pD}$. All balanced terms have radial degree $pD+r$ with $r\ge0$. The ratio
\[
 \frac{M_{pD+r}}{M_{pD}}=\prod_{i=1}^r\frac{pD+i}{pD+b+i}
\]
is integral and vanishes modulo the place for $r\ge p$. For $0<r<p$ the coefficient vanishes by Frobenius. The residue is $C^p\ne0$, contradicting eventual vanishing.
\end{proof}

At $b=1/2$, the witness $P_2$ also occurs in the Hopf construction of \cite[Eq.~(3.3)]{compact}. On the unit sphere in $\C^2$ its coordinates satisfy $v=\bar u$ and $\tau^2=1-uv$ in the notation of that paper. Substituting $a=1$ gives $(1+u)(v-(2+u)\tau^2)=P_2(u,\bar u)$. The variable $\tau$ is uniform on $[-1,1]$, so $|u|^2=1-\tau^2$ has precisely this beta law. Thus this particular failure is already implicit there.

\section{The generalized Image Conjecture in two variables}
Write $A=\C[x,y]$, $g=1-z\bz$ and $w=g^{b-1}$, where $b>0$. Consider
\[
 \Lambda_z=\partial_z-(b-1)\frac{\bz}{g},\qquad
 \Lambda_{\bz}=\partial_{\bz}-(b-1)\frac{z}{g},
 \qquad \partial_z=(\partial_x-i\partial_y)/2.
\]
They commute on $A[g^{-1}]$, since on the open disk $\Lambda_v h=w^{-1}\partial_v(wh)$. Following Zhao \cite[Eq.~(3.1)]{zhao}, take polynomial inputs and intersect the sum of their images with $A$.

\begin{proposition}\label{image}
Let $I_b=A\cap(\Lambda_z A+\Lambda_{\bz} A)$. Then $I_1=A$ and $I_b=\ker L_b$ for $b\ne1$. In particular $I_b$ is Mathieu exactly when $b=1$ or $b$ is irrational.
\end{proposition}
\begin{proof}
For $b=1$ ordinary polynomial differentiation is onto. Suppose $b\ne1$. If $a,c\in A$ give a polynomial $H=\Lambda_z a+\Lambda_{\bz}c$, then $g\mid \bz a+zc$. By the divergence theorem,
\[
 \int_{|z|<r}w H\,dx\,dy
 =\int_{|z|=r}w\,\frac{\bz a+zc}{2r}\,ds .
\]
Here $ds$ denotes arc length. The integrand on the right is $O((1-r^2)^b)$ as $r\uparrow1$, even when $w$ is unbounded. On the left $wH$ is integrable, proving $I_b\subseteq\ker L_b$.

For the reverse inclusion use the generalized Zernike polynomials, up to normalization \cite[Eq.~(2.10)]{zernike},
\[
 U_{ij}=\Lambda_z^i\Lambda_{\bz}^j g^n=w^{-1}\partial_z^i\partial_{\bz}^j g^{n+b-1},
 \qquad n=i+j.
\]
For $s\ge1$ we have
$\Lambda_v(g^s h)=g^{s-1}(g\partial_v h+(s+b-1)(\partial_v g)h)$.
Thus $\deg U_{ij}\le n$, and for $n>0$ the input to the last operator is polynomial.

Integrating $wU_{ij}=\partial_z^i\partial_{\bz}^j g^{n+b-1}$ by parts $n$ times kills all tests of degree below $n$. Boundary terms vanish because derivatives of order at most $n-1$ are $O(g^b)$. Against the test $z^i\bz^j$ without conjugation the integral is $(-1)^n i!j!\int_\D g^{n+b-1}\,dx\,dy\ne0$. Thus the degree is $n$. At fixed $n$ the angular weights $j-i$ are distinct, giving Hermitian orthogonality. Counting dimensions shows these polynomials form a basis. All except $U_{00}=1$ span the kernel. Theorem~\ref{weights} gives the final assertion.
\end{proof}

The basis satisfies Zhao's Definition 2.1 and Eq.~(2.4) with both polynomial factors equal to $g$. For $b>1$ the operators are obtained by an invertible constant matrix from the two real weighted derivatives in \cite[Example 2.2(4)]{zhao}. The parameter there is $\mu=b-1/2$. The sum of images is unchanged. We use the complex pair to obtain orthogonality within each degree, as permitted by the commuting-operator formulation of \cite[Conjecture 3.1]{zhao}.

For example, take $b=2$. Theorem~\ref{weights} with $h=2$, $d=1$ and Proposition~\ref{image} give
\[
 (P^2)^m\in I_2,\qquad z^2(P^2)^m\notin I_2,\qquad
 L_2(z^2P^{2m})=\frac{2}{(2m+1)(2m+2)}.
\]
This is a counterexample to that conjecture in two real variables. At uniform weight the cubic of Theorem~\ref{cubic} concerns the integration kernel alone.

\section{The one-variable Rodrigues case}
We use the first-order, constant-leading-coefficient framework in \cite[Lemma 2.5]{zhao}. The following statement includes all the univariate classical weights in \cite[Conjectures 5.2 and 5.5]{ez}. We give the moment reduction to avoid any assumptions about endpoint regularity.

\begin{theorem}\label{one}
Let $D=c\,d/dx+r(x)$ with $c\in\C^\times$ and $r\in\C(x)$. Suppose there is a polynomial $g$ such that the sequence $D^n(g^n)$, $n\ge0$, consists of polynomials of degree $n$ orthogonal for a positive real-line measure of infinite support with all moments finite. Then $I=\C[x]\cap D(\C[x])$ is Mathieu. If $I$ is proper, no nonzero polynomial has all sufficiently high powers in $I$.
\end{theorem}
\begin{proof}
Normalize the mass to one and write $L$ for integration. Divide $D$ by $c$ and put $\ell=Dg$, a polynomial of degree one. For $s\ge1$,
\[
 D(g^s h)=g^{s-1}\{gh'+((s-1)g'+\ell)h\}.
\]
Thus every nonconstant member of the orthogonal basis belongs to $I$, which contains $\ker L$. If $I$ is the whole ring we are done. Otherwise $I=\ker L$ by codimension one. Also $D^2(g^2)=g(g''+\ell')+\ell(g'+\ell)$ has degree two. For $\deg g>2$ the term $gg''$ would have strictly highest degree. Hence $\deg g\le2$.

Center the real variable at its mean. By orthogonality $\ell=-\kappa x$ with $\kappa\ne0$. Applying $L$ to $D(gh)$ gives the Pearson identity
\begin{equation}\label{pearson}
 L(Sh')=L(xh),\qquad S=g/\kappa=ax^2+bx+c_0 .
\end{equation}
Here $S$ is real, since $\operatorname{Im} S$ integrates to zero against every real polynomial, including itself. Also $L(S)=L(x^2)>0$.

Put $M_j=L(x^j)$. If $a>0$, apply \eqref{pearson} to $x^{2n+1}$ to obtain
\[
 (a-1/(2n+1))M_{2n+2}\le |b|\sqrt{M_{2n}M_{2n+2}}+|c_0|M_{2n}.
\]
Thus $M_{2n+2}/M_{2n}$ is bounded, forcing bounded support by comparison with the contribution from $|x|>R$ for large $R$. Let $l<r_0$ be the support extrema. Taking $h=(x-l)^{n+1}$ and dividing by $(n+1)L((x-l)^n)$ gives $S(r_0)=0$ since the reweighted probabilities concentrate at $r_0$ and the right side tends to zero. Similarly $S(l)=0$. An upward quadratic would now be nonpositive on the support, a contradiction.

Since $a\le0$, \eqref{pearson} determines all moments recursively since the coefficient of $M_{n+1}$ is $1-na$. Moreover $c_0=(1-a)M_2>0$.
\begin{itemize}
\item If $S$ is constant, the moments are those of a centered Gaussian of variance $c_0$.
\item If $S=bx+c_0$ with $b\ne0$, the variable $y=x/b+c_0/b^2$ satisfies $L(yh'(y))=L((y-c_0/b^2)h(y))$. Its moments are $(c_0/b^2)_n$.
\item If $a<0$, write $S=k(x-l)(r_0-x)$ with $l<0<r_0$ and $k=-a$. With $y=(x-l)/(r_0-l)$, \eqref{pearson} gives $L(y^n)=(\alpha)_n/(\alpha+\beta)_n$ where $\alpha=-l/(k(r_0-l))$ and $\beta=r_0/(k(r_0-l))$.
\end{itemize}
In the Gaussian case apply \cite[Corollary 5]{radial} after adding an independent Gaussian, since a nonconstant polynomial in the first coordinate has both extreme angular weights in its top degree. The second case follows from \cite[Theorem 1]{radial} in rank zero. The third follows from \cite[Lemma 2]{beta}, whose hypotheses allow arbitrary positive real shapes. In each case only the zero polynomial can have eventually vanishing moments. The argument requires equality of moments alone.
\end{proof}

\section{Rotation-invariant measures in higher dimensions}
\begin{theorem}\label{allradial}
Let $\nu$ be a rotation-invariant probability measure on $\mathbb R^N$, $N\ge3$, with all moments finite. Put $Z=(x_1+ix_2)/\sqrt2$, $W=\overline Z$, $T=x_3$ and
\[
 F=(1+Z)\bigl(W-\tfrac12(2+Z)T^2\bigr).
\]
For all $m\ge1$,
\[
 \E_\nu F^m=0,\qquad
 \E_\nu[ZF^m]=\frac{m!}{2^m(N/2)_m}\E_\nu\|x\|^{2m}.
\]
Consequently the integration kernel is Mathieu exactly for $\nu=\delta_0$.
\end{theorem}
\begin{proof}
Give $Z,W,T$ weights $1,-1,0$. Each term of the quartic from \cite[Theorem 5.1]{gmc} has degree equal to its weight plus two. Averaging over rotations of the first plane keeps only weight zero. Thus for both $F^m$ and $ZF^m$ the surviving part is homogeneous of degree $2m$. The spherical average at radius $r$ is its unit-sphere average times $r^{2m}$. For a standard Gaussian in $\mathbb R^N$ the two averages over the full law are $0,m!$ by \cite[Theorem 5.1]{gmc}, and the radial moment is $2^m(N/2)_m$ by polar integration. This determines both unit-sphere averages. Average over the radii of $\nu$ to conclude. At the origin the kernel is an ideal.
\end{proof}
In particular the integration kernel fails to be Mathieu on every uniform ball of positive radius in real dimension at least two, using Theorem~\ref{cubic} in dimension two. Invertible affine changes of variables give the same conclusion for solid ellipsoids.

\paragraph{A direct check of the Gaussian input.}
For independent standard real Gaussian coordinates,
$\E[Z^aW^b]=\mathbf1_{a=b}a!$ and $\E[T^{2j}]=(2j)!/(2^jj!)$.
Writing $v(s)=-\tfrac12(1+s)(2+s)$ and expanding according to the number $j$ of factors $v(Z)T^2$ gives, for any polynomial $A$,
\begin{align*}
 \frac{\E[A(Z)F^m]}{m!}
 &=\sum_{j=0}^m \frac{(-1)^j}{4^j}\binom{2j}{j}
 [s^{m-j}]A(s)(1+s)^m(2+s)^j\\
 &=[s^m]A(s)(1+s)^m(1+s(2+s))^{-1/2}\\
 &=[s^m]A(s)(1+s)^{m-1}.
\end{align*}
The square root is the formal branch with constant term one, and terms $j>m$ cannot contribute. Taking $A=1,s$ recovers the two inputs of Theorem~\ref{allradial}. The argument follows \cite[Section 5]{gmc}. The additional observation is that the cancellations take place at each radius separately.

\begin{corollary}
For first-order Rodrigues operators with constant leading coefficients, the assertion of \cite[Conjecture 3.1]{zhao} holds universally in dimension one and fails in every dimension at least two.
\end{corollary}
\begin{proof}
Use Theorem~\ref{one} in one variable and Proposition~\ref{image} at $b=2$ in two. In dimension $N\ge3$ take $D_i=\partial_{x_i}-x_i$ for standard Gaussian measure. The Rodrigues polynomials obtained with all factors 1 are products of the one-variable Hermite polynomials up to sign. Integration by parts annihilates the summed image. Conversely, modulo that image $x_i h$ reduces to $\partial_{x_i}h$, so every polynomial reduces to a constant. The image is exactly the integration kernel, which fails by Theorem~\ref{allradial}. The Hermite connection was noted in \cite[p.~1]{devz}.
\end{proof}

\section{A homogeneous application in four variables}
The Generalized Vanishing Conjecture \cite[p.~6]{essen} asks whether $\Lambda^m(P^m)=0$ for every positive $m$ implies $\Lambda^m(QP^m)=0$ for all sufficiently large $m$ for each fixed $Q$, when $\Lambda$ has constant coefficients. Dvorsky \cite[Theorem 1.1]{dvorsky} gives a five-variable example. Van Rijn \cite[Theorems 1.1, 8.1 and 10.2]{vr} proves that in characteristic zero the assertion holds for at most two variables and fails from three onward. His ternary construction uses a homogeneous polynomial of degree twelve. The degree calculation in Theorem~\ref{allradial} gives the following alternative with one extra variable.

\begin{proposition}\label{lift}
In independent variables $Z,W,T,S$ put
\[
 H=(S+Z)\bigl(S^2W-\tfrac12(2S+Z)T^2\bigr),\qquad
 D=2\partial_Z\partial_W+\partial_T^2.
\]
For $\Lambda=(D+\partial_S^2)^2$ and also for $\Lambda=\partial_S^2D$ we have
$\Lambda^m(H^m)=0$ and $\Lambda^m(ZH^m)\ne0$ for every $m\ge1$.
\end{proposition}
\begin{proof}
Evaluate at the Gaussian coordinates of Theorem~\ref{allradial}, with $S$ an independent standard real Gaussian. Homogenization multiplies each term of weight $j$ in $F$ by $S^{2-j}$. The weight-zero parts of $H^m$ and $ZH^m$ are therefore the corresponding parts of $F^m$ and $ZF^m$ multiplied by $S^{2m}$ and $S^{2m+1}$, respectively. Hence
\[
 \E H^m=0,\qquad \E[SZH^m]=(2m+1)!!\,m!.
\]
For a homogeneous polynomial $B$ of degree $2k$ in standard Gaussian coordinates, $\Delta^k B=2^kk!\E B$ by expansion on monomials. Here $\Delta=D+\partial_S^2$. Applying the formula first to $H^m$ and then to $\partial_S(ZH^m)$, with Gaussian integration by parts, gives
\[
 \Delta^{2m}H^m=0,\qquad
 \partial_S\Delta^{2m}(ZH^m)=2^{2m}(2m)!(2m+1)!!\,m!.
\]
For the second operator, $\partial_S^{2m}D^m H^m$ is constant. Only the coefficient of $S^{2m}$ contributes, and $D^m$ on that coefficient gives $2^mm!\E F^m=0$. Likewise the coefficient of $S^{2m+1}$ in $ZH^m$ gives
\[
 \partial_S(\partial_S^2D)^m(ZH^m)=(2m+1)!\,2^m(m!)^2.
\]
All identities descend to any characteristic-zero field since the displayed polynomials and operators have rational coefficients.
\end{proof}

The ternary example of \cite[Theorem 8.1]{vr} also admits a linear multiplier. In that paper's coordinates set $\rho=t^2+xy$, $B=(\rho+x^2)(y\rho^2-2xt^2\rho-x^3t^2)^2$ and $D_3=4\partial_x\partial_y+\partial_t^2$. Van Rijn proves $D_3^{6m}B^m=0$ and $D_3^{6m+1}(x^2B^m)\ne0$. Commuting past one factor of $x$ gives
\[
 D_3^{6m+1}(x^2B^m)=4(6m+1)\partial_y D_3^{6m}(xB^m),
\]
since $D_3^{6m+1}(xB^m)=0$ by degree. Thus $Q=x$ suffices. These examples concern the generalized conjecture with higher-order operators.

\paragraph{Verification.}
The \href{https://github.com/octonion/mathematics/tree/a4075cd2aada4be3f0d58d4b14044b4ed7051ea7/gmc/disk}{accompanying scripts} test the disk identities, the quadratic elimination, the Rodrigues basis, reductions at inert primes, the moment recurrences and the differential applications. The polygon quadrature is numerical. The proofs above use no numerical approximations.

\section*{Acknowledgments and disclosure}
Christopher D. Long directed the research. OpenAI ChatGPT and Codex assisted with mathematical arguments, literature searches, drafting, adversarial review and computational checks. The text is primarily AI-generated. Human understanding covers the statements and results. The proofs have not been independently verified by a human or formalized.
Correspondence to \href{mailto:galizur@gmail.com}{\texttt{galizur@gmail.com}}.

\begingroup
\small\raggedright

\endgroup
\end{document}